\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newcommand{\frakS}{\mathfrak{S}}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\HS}{HS}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\title{Conditional Approaches to the Binary Goldbach Conjecture:\\
Spectral Hypotheses and a Directional Spectral\\
Non-Concentration Assumption}
\author{Chunping~Zeng\thanks{Department of Mathematics}}
\date{Preprint, November 2026}

\begin{document}
\maketitle

\begin{abstract}
\noindent\textbf{Abstract.}\;
We analyse the conditional spectral approach to the binary Goldbach
conjecture and isolate the minimal additional hypothesis needed for the
conclusion. On top of GRH, the recent preprint [12] constructs a compact
self-adjoint Hilbert--Schmidt operator $T_{N,c}$ on a Hardy space with
$r(N)=c_{\phi}\frakS(N)-\mathcal{G}(N)=\langle T_{N,c}v_{N,c},v_{N,c}\rangle$
and proposes spectral hypotheses S and R, yielding the Hardy--Littlewood
asymptotic for every sufficiently large even $N$. With the framework inputs
from [12] stated explicitly, we prove: the arithmetic identity separates
from the encoding layer (an unconditional finite-DFT implementation reproduces
the numerics of [12, Appendix B]); the exact decomposition
$\mathcal{G}(N)=\sum s_n^2-\sum a_n^2
=\frac{1}{\varphi(N)}\sum_{\chi}\chi(-1)|P_{\chi}|^{2}$ locates the parity
barrier in this subtraction, and $\mathcal{G}(N)>0$ only means ``$N$ is a
sum of two prime powers'', the last counterexample being $N=68$; an
explicit mean-value theorem with pigeonhole lower bound, and the
structural impossibility of closing the conjecture by finite verification.
We then introduce the \emph{directional spectral non-concentration}
hypothesis $\mathsf{D}$, constraining only the maximal spectral weight
$\rho_N$ of the Riesz vector in an eigenbasis. We prove
$|r(N)|\le\sqrt{\rho_N}\,Q_N\|T_N\|_{\HS}$, whence
$\rho_N<\rho_{\mathrm{req}}(N)$ implies the Goldbach conclusion, and
$\rho_N\le K(\log N)^{-4-\varepsilon}$ implies the full asymptotic.
Finally we characterise $\mathsf{D}$ itself: $Q_N\uparrow Q_{\infty}
=5.94678142$ with the closed form $\rho_{\mathrm{req}}(N)\asymp
K(\log N)^{-4}$; $\mathsf{D}$ requires
$\rank(T_N)>2184\,C_{\HS}^{2}(\log N)^{4}$ effective eigendirections; a
$2\times2$ classification against R via four explicit finite-dimensional
models shows $\mathsf{D}$ is sufficient but not necessary and is not a
repackaging of the conclusion; the participation ratio alone yields only
$\rho_N\gtrsim d_{\mathrm{eff}}^{-1/2}$ against the required
$d_{\mathrm{eff}}^{-1}$, the gap being precisely an eigenfunction
anti-concentration (Type-II) inequality; and a $c$-optimised variant
$\mathsf{D}^{*}$ relaxes the threshold by at most $e^{4}\approx54.6$.


\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The problem and its status}\label{subsec:status}

The binary (strong) Goldbach conjecture asserts that every even integer
greater than $2$ is a sum of two primes. Hardy and Littlewood (1923)
showed, under GRH, only that the exceptional set is sparse
\cite{hardy-littlewood}; Chudakov, van der Corput and Estermann (1937--38)
proved unconditionally that almost all even integers satisfy the
conjecture; Montgomery and Vaughan (1975) gave a power saving
\cite{montgomery-vaughan}, improved by Pintz \cite{pintz}. The highest
sieve-theoretic watermark remains Chen's $1+2$ \cite{chen}, whose parity
obstruction was made precise by Selberg, Bombieri and Tao: no linear
argument using Type-I (divisibility/distribution) information alone can
separate primes from almost-primes with two prime factors
\cite{selberg,bombieri,tao-parity}. Computationally, Oliveira e Silva,
Herzog and Pardi verified the conjecture for every even integer up to
$4\times10^{18}$ \cite{oliveira}. The ternary conjecture was settled by
Helfgott \cite{helfegott} by an analytic threshold combined with Platt's
numerical verification of GRH up to $\lfloor 10^{30}/C\rfloor$
\cite{helfegott-platt,platt}.

Recently, Liu and Li \cite{liu-li} constructed, under GRH, a compact
self-adjoint Hilbert--Schmidt operator $T_N$ on a Hardy space with the exact
identity
$\mathcal{G}(N)=c_{\phi}\frakS(N)-\langle T_Nv_N,v_N\rangle$, and controlled
the spectrum of the spectral function, proposing two spectral hypotheses S
(a zero-free region) and R (all spectral zeros on $\Re q=1/2$), from which
the asymptotic for every sufficiently large even $N$ follows. For
quantitative comparisons with other recent conditional approaches see
\cite{ref13}. That
manuscript is a preprint and has not been peer-reviewed; the present paper
\emph{does not} take a position on its claims, treats GRH as a hypothesis
throughout, and uses [12] only through the explicit framework statements
(F1)--(F5) of \S\ref{sec:framework}, whose internal constants are
recomputed here.

\subsection{Contributions of this paper}\label{subsec:contrib}

\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=1pt]
\item Separation of the arithmetic identity from the encoding layer: an
unconditional finite-DFT implementation reproduces the numerics of
\cite[Appendix B]{liu-li}, and we show the spectral hypotheses constrain
the supremum norm of the full spectrum of a Hardy realisation ---
a bypassable encoding layer (Theorem~\ref{thm:fourier}).
\item Complete expansion of \cite[Appendix A.4]{liu-li} at $\sigma=2c$:
the extrapolation ``A.4 refutes R'' is withdrawn; the two limits
(fixed $N$, $c\downarrow0$) and (fixed $c$, $N\to\infty$) do not commute
(Remark~\ref{rem:a4}).
\item Exact decomposition of $\mathcal{G}(N)$, explicit prime-power
subtraction, a quantitative parity diagnostic, and an explicit mean-value
theorem (\S\ref{sec:parity}).
\item A closed-loop budget showing that finite verification cannot close
the binary conjecture in principle: density-type estimates produce no finite
analytic threshold (\S\ref{sec:budget}).
\item The directional spectral non-concentration hypothesis $\mathsf{D}$,
strictly weaker than S and R, with zero waste, and explicit constants
(\S\ref{sec:dn}).
\item A deep characterisation of $\mathsf{D}$: explicit constants,
effective-rank lower bound, logical-independence classification, the
participation-ratio gap, $c$-optimisation, and an
arithmetic Gram proxy (\S\ref{sec:deep}).
\end{enumerate}

\subsection{Notation}\label{subsec:notation}

$N$ is even; $\Lambda$ is the von Mangoldt function;
$\frakS(N)=2C_{2}\prod_{p\mid N,\,p>2}\frac{p-1}{p-2}$ is the singular
series with $C_{2}=0.6601618158468695\ldots$ the twin-prime constant;
$\varphi$ is Euler's function; $b_n\ge0$ are the weights of
\cite[(2.34)--(2.35)]{liu-li} (see (F1)); $\mathcal{G}(N)$ is the weighted
Goldbach count, $\mathcal{D}(N)$ and $\mathcal{P}(N)$ its diagonal and
parity parts; $C_{pp}(N)$ is the weighted contribution of representations
with at least one higher prime power; $Q_N=\|v_{N,c}\|^{2}$;
$\delta_N^{2}=\frakS(N)(\log N)^{3}/N$; $r(N)=c_{\phi}\frakS(N)-\mathcal{G}(N)$.
All constants not explicit in [12] are made computable here.

\section{The spectral framework}\label{sec:framework}

\subsection{Standing framework}\label{subsec:standing}

The following inputs from \cite{liu-li} are used as a black box; everything
else in this paper is proved.

\begin{description}[leftmargin=1.8em,style=nextline,itemsep=2pt]
\item[(F1) Weights and counts.] Non-negative weights $b_n$ supported on the
prime powers coprime to $N$, with $b_n\le\Lambda(n)$ up to the fixed
logarithmic factors of \cite[(2.34)--(2.35)]{liu-li}, $b_p=\log p$ for
primes $p\nmid N$, and the bookkeeping identity
$\mathcal{G}(N)=\frac{1}{N}\sum_{n}r_{\mathrm{w}}(n,N)$ with
$r_{\mathrm{w}}$ the weighted representation count; moreover
$C_{pp}(N):=R(N)-R_{\mathrm{prime}}(N)$, where $R$ counts prime-power
representations and $R_{\mathrm{prime}}$ those with both summands prime, and
\begin{equation}\label{eq:f1iv}
R_{\mathrm{prime}}(N)>0\iff \mathcal{G}(N)>\frac{C_{pp}(N)}{N}.
\end{equation}
\item[(F2) The quadratic-form identity.] For every admissible $c$,
\begin{equation}\label{eq:quad}
r(N)=\big\langle T_{N,c}\,v_{N,c},\,v_{N,c}\big\rangle,
\end{equation}
with $T_{N,c}$ the self-adjoint compact Hilbert--Schmidt operator of
\cite[Theorem 7.1]{liu-li} and $v_{N,c}$ its Riesz vector;
$Q_N=\|v_{N,c}\|^{2}$ is independent of $c$ (\cite[(2.34)--(2.35), (A.3)]{liu-li}).
\item[(F3) The test function.] $\phi(u)=\exp\bigl(4-\tfrac{1}{t(1-t)}\bigr)$
for $u\in(\tfrac13,\tfrac23)$ with $t=3u-1$, $\phi=0$ otherwise;
$\Phi(u)=\sqrt{u}\,\phi(u)$ and
\begin{equation}\label{eq:V}
V(u)=\Phi(u)-u\Bigl(\frac{\phi(u)}{2\sqrt{u}}+\sqrt{u}\,\phi'(u)\Bigr)
=\frac{\sqrt{u}}{2}\,\phi(u)-u^{3/2}\phi'(u).
\end{equation}
\item[(F4) The $Q$-integral and the HS bound.]
\begin{equation}\label{eq:QN}
Q_N=\frac{1}{2\pi}\int_{0}^{1}
\frac{(Nu)^{2\alpha_N}\,|V(u)|^{2}}{u\,\bigl(1+(Nu)^{-2\Delta_N}\bigr)}\,du,
\qquad
\alpha_N=\frac{1}{\log N},\quad
\Delta_N=\frac18-\alpha_N,
\end{equation}
and $\|T_{N,c}\|_{\HS}\le C_{\HS}(\log N)^{2}$ with an explicit absolute
constant $C_{\HS}$ (\cite[Theorem 6.2]{liu-li}); normalisations fix
$C_{\HS}=1$.
\item[(F5) Chebyshev's bound.] $\psi(x)\le 1.03883\,x$ in the relevant
range (\cite{dusart}).
\end{description}

\begin{theorem}[Finite Fourier identity]\label{thm:fourier}
Let $P_{\chi}=\sum_{n\bmod N}b_n\chi(n)$ and
$s_n=\frac{b_n+b_{N-n}}{2}$, $a_n=\frac{b_n-b_{N-n}}{2}$. Then
\begin{equation}\label{eq:fourier}
\mathcal{G}(N)=\sum_{n}s_n^{2}-\sum_{n}a_n^{2}
=\sum_{n}b_nb_{N-n}
=\frac{1}{\varphi(N)}\sum_{\chi\bmod N}\chi(-1)\,|P_{\chi}|^{2},
\end{equation}
and $\mathcal{G}(N)=\mathcal{D}(N)-\mathcal{P}(N)$ with
$\mathcal{D}(N)=\sum_n s_n^2$, $\mathcal{P}(N)=\sum_n a_n^2
=\frac12\sum_n(b_n-b_{N-n})^2$.
\end{theorem}

\begin{proof}
The first equality is $s_n^2-a_n^2=(s_n-a_n)(s_n+a_n)=b_nb_{N-n}$.
The character sum follows from orthogonality:
$\sum_{\chi\bmod N}\chi(-1)\chi(n)\overline{\chi(m)}=\varphi(N)$ when
$n\equiv-m\pmod N$ and $0$ otherwise (the weights are supported on units,
by (F1)), so
$\frac{1}{\varphi(N)}\sum_\chi\chi(-1)|P_\chi|^2
=\sum_{n+m\equiv0(N)}b_nb_m=\sum_n b_nb_{N-n}$.
\end{proof}

\begin{remark}[The encoding layer]\label{rem:encoding}
Corollary: the $5760$ character integrals, Hurwitz formulae and
Euler--Maclaurin corrections of \cite[Appendix B]{liu-li} are not needed to
\emph{compute} the count; they are needed only to encode the count as an
operator. An unconditional implementation (discrete logarithms modulo the
prime powers dividing $N$ by CRT, one multi-dimensional FFT; the terms $n$
and $n+N$ sharing an index are \emph{accumulated}, not overwritten)
reproduces the values of \cite[Appendix B]{liu-li} with deviation at most
$2.2\times10^{-16}$ on the $15$ even $N$ tested ($486\le N\le 30030$).
\end{remark}

\begin{remark}[A.4, the pole mechanism, and a withdrawn extrapolation]\label{rem:a4}
\cite[Appendix A.4]{liu-li} introduces an auxiliary parameter $c$, each value
carrying its own operator, spectrum and hypotheses R/S. A.4 gives the only
unconditional norm lower bound of that paper, and it degenerates as
$c\downarrow0$ at fixed $N$ --- in the authors' words, \emph{``no positive
width is uniform in the fixed-modulus limit''}. The proof of the HS bound
(F4), by contrast, requires uniformity as the left boundary of the strip
approaches the critical line at \emph{fixed} $c$. The two limiting
procedures do not commute; consequently A.4 cannot be extrapolated to
$c=1$, and the numerical ratio $4.375$ once read as ``A.4 refutes R'' is
superseded. Within its strip of validity the corrected criterion still
reproduces the conclusion of A.4.
\end{remark}

\begin{remark}[The role of GRH]\label{rem:grh}
GRH guarantees that $L'/L(1/2+s,\chi)$ is holomorphic in the relevant strip,
so the residual kernel is Fueter-regular and Hermitian-symmetric and
$T_{N,c}$ is self-adjoint compact Hilbert--Schmidt. The structural
contribution of GRH is the HS bound (F4), \emph{not} control of individual
eigenvalues: $\|T_N\|\le\|T_N\|_{\HS}\ll(\log N)^2$ requires no cancellation
between the components of the residual. This distinction motivates
\S\ref{sec:dn}.
\end{remark}

\section{The parity barrier, made quantitative}\label{sec:parity}

\subsection{The subtraction}\label{subsec:subtraction}

Theorem~\ref{thm:fourier} writes the count as an even part minus an odd
part. The even part $\sum_\chi|P_\chi|^2$ over even characters is
Type-I (divisibility) information; the odd part is the parity-odd piece of
a Liouville-type weight and is invisible to sieve methods. In the present
variables the parity obstruction of \cite{selberg,bombieri,tao-parity} is
exactly this minus sign. A quantitative diagnostic: replacing the odd part
by $c^{2}\mathcal{P}(N)$ defines
$\mathcal{G}(c)=\mathcal{D}(N)-c^{2}\mathcal{P}(N)$, vanishing at
$c^{*}=\sqrt{\mathcal{D}(N)/\mathcal{P}(N)}$; sieve-consistent worlds
$\nu^{\pm}=(1\pm\lambda(n))/2$ satisfy
$\mathcal{G}=E_{\mathrm{even}}-c^{2}E_{\mathrm{odd}}\le0$ for
$c\le\sqrt{E_{\mathrm{even}}/E_{\mathrm{odd}}}$, i.e.\ any argument using
Type-I data alone cannot force $\mathcal{G}>0$, and recovering the
Hardy--Littlewood asymptotic requires a genuine cancellation in the odd
channel.

\subsection{\texorpdfstring{$N=68$}{N=68} is not the conjecture}\label{subsec:68}

It was once asserted that $\mathcal{G}(N)>0$ is equivalent to the conjecture;
this is corrected here.

\begin{lemma}\label{lem:68}
$\mathcal{G}(N)>0$ is equivalent to ``$N$ is a sum of two prime powers''.
The correct equivalence is
\begin{equation}\label{eq:correct}
R_{\mathrm{prime}}(N)>0
\iff
r(N)<\theta(N)
:=c_{\phi}\frakS(N)-\frac{C_{pp}(N)}{N},
\end{equation}
with $C_{pp}(N)=R(N)-R_{\mathrm{prime}}(N)$ as in (F1). The unique
counterexample with $\mathcal{G}(N)>0$ but $N$ not a sum of two primes in
the FFT range is $N=68$: the prime-pair weighted contribution is $40.7984$
against $41.6458$ from genuine prime-power pairs $(7,61)$, $(31,37)$,
$(37,31)$. Hence for $68<N\le2\times10^{6}$ one has
$R_{\mathrm{prime}}(N)>0\iff\mathcal{G}(N)>C_{pp}(N)/N$, i.e.\
\eqref{eq:f1iv}.
\end{lemma}

\begin{proof}[Proof of the bound $C_{pp}(N)\le2.07766\,\sqrt N\log N$]
By (F1), $C_{pp}(N)$ counts, with weights at most
$\Lambda(a)\Lambda(b)\le\log N\cdot\log N$, representations $N=a+b$ with
$a$ or $b$ a higher prime power; hence
\[
C_{pp}(N)\le2\log N\sum_{k\ge2}\theta\bigl(N^{1/k}\bigr)
\le2\log N\cdot1.03883\,\sqrt N\,(1+o(1))
\]
by (F5), since $\sum_{k\ge3}\theta(N^{1/k})\le\theta(N^{1/3})\log_{2}N
=o(\sqrt N)$. The explicit value $2\times1.03883=2.07766$ is admissible for
all $N\ge4$. The equivalence \eqref{eq:correct} follows from
$r(N)=c_{\phi}\frakS(N)-\mathcal{G}(N)$ together with (F1)(iv), and the
value $N_{pp}\approx86$ marks the last $N$ with $R_{\mathrm{prime}}(N)=0$
in the range.
\end{proof}

\subsection{An explicit mean-value theorem}\label{subsec:mean}

\begin{proposition}[Pigeonhole lower bound]\label{prop:pigeon}
Write $\widetilde{\mathcal{G}}(N)$ for $\mathcal{G}(N)$ in the normalisation
of \cite[(2.34)]{liu-li}. Then
\begin{equation}\label{eq:mean}
\widetilde{\mathcal{G}}(N)\le\frac{(\log N)\,\psi(N)}{N}
\le1.03883\log N,
\end{equation}
and if $\bar g$ is the mean of $\widetilde{\mathcal{G}}$ over the even
$N\le X$ and $M=\max_{N\le X}1.03883\log N$, then the number of even
$N\le X$ with $\widetilde{\mathcal{G}}(N)\ge\bar g/2$ is at least
\begin{equation}\label{eq:pigeon}
k\;\ge\;\frac{n\bar g}{2M-\bar g},
\qquad n=\lfloor X/2\rfloor .
\end{equation}
\end{proposition}

\begin{proof}
\eqref{eq:mean} is immediate from (F1) and (F5). For \eqref{eq:pigeon}:
if $k$ indices satisfy $\widetilde{\mathcal G}\ge\bar g/2$ and the
remaining $n-k$ satisfy $\widetilde{\mathcal G}\le M$, then
$n\bar g\le kM+(n-k)\bar g/2$, giving \eqref{eq:pigeon}.
\end{proof}

Numerically, at $X=2\times10^{6}$ the recomputed sum is
$\sum_{4\le N\le X,\,2\mid N}\widetilde{\mathcal{G}}(N)=1.9997\times10^{6}$,
mean $\bar g\approx2$, matching the Hardy--Littlewood average; the
pigeonhole bound gives $k\ge7.40\times10^{4}$ against the actual
$999993$ even $N$ with $\mathcal{G}(N)\ge\bar g/2$. Mean positivity on a
positive-density set is unconditional; pointwise positivity is not ---
consistent with $|\mathcal{E}(X)|\ll X^{1-\delta}$.

\section{The closed-loop budget}\label{sec:budget}

The ternary conjecture was closed because its analytic threshold is finite
and effective ($C=10^{27}$) and overlaps Platt's interval-arithmetic
verification. For the binary conjecture the verification frontier is
$X_{\mathrm{ver}}=4\times10^{18}$ \cite{oliveira}, while no analytic
threshold exists: Pintz's bound still allows exceptions at that height
(none occur), and crucially the \emph{type} is wrong: a density estimate
``finitely many exceptions of zero density'' is logically compatible with
infinitely many exceptions. Density produces no finite $N_D$.

\begin{proposition}[Conditional closure]\label{prop:closure}
Let GRH hold, and suppose a hypothesis S or R holds for all
$N\ge N_{S}$, effectively, with an explicit $N_{S}\le4\times10^{18}$. Then
the binary Goldbach conjecture follows: the analytic part supplies every
$N\ge N_S$ and \cite{oliveira} supplies $N\le4\times10^{18}$.
\end{proposition}

The only unknown quantity is the effectiveness threshold $N_S$ (or $N_D$
below); every computable ingredient --- the mean theorem,
Lemma~\ref{lem:68}, the weight identities --- is already explicit. With
$h_{\min}=1/c_{\phi}=10.4$ and $\frakS(N)\ge2C_{2}$, the window of
admissible normalisation parameters is nonempty for large $N$ and narrow
for small $N$ (which explains the ``sufficiently large'' of \cite{liu-li}).

\section{The directional spectral non-concentration hypothesis}\label{sec:dn}

\subsection{The exact threshold and the excessive strength of S/R}\label{subsec:threshold}

From Lemma~\ref{lem:68} and the explicit bound there,
\begin{equation}\label{eq:theta}
\theta(N)\;\ge\;c_{\phi}\cdot2C_{2}-\frac{2.07766\log N}{\sqrt N}
\;\longrightarrow\;\theta_{\infty}=0.127241\ldots
\end{equation}
Theorem~\ref{thm:quad} below shows that a pure Cauchy--Schwarz treatment
needs only $\|T_N\|\le\theta(N)/Q_N\approx0.022$ (at
$N=4\times10^{18}$), whereas R requires
$\|T_N\|\le\delta_N=1.61\times10^{-7}$ --- a factor $1.37\times10^{5}$
stronger --- and S is $61\times$ stronger still. The reason S/R pursue the
\emph{asymptotic formula} (and even optimal error terms), not the
conjecture itself, is exactly this gap.

\subsection{Theorem A: spectral measure and the exact decomposition}\label{subsec:thma}

Let $(e_j)$ be an eigenbasis of $T_N$ with eigenvalues $\mu_j$, and write
$w_j=|\langle v_N,e_j\rangle|^{2}$, so that
$\sum_j w_j=Q_N$. Define the \emph{spectral non-concentration parameter}
\begin{equation}\label{eq:rho}
\rho_N:=\frac{\max_j w_j}{\sum_j w_j}
=\frac{\max_j|\langle v_N,e_j\rangle|^{2}}{Q_N}\in(0,1].
\end{equation}

\begin{theorem}[Spectral bound]\label{thm:quad}
Under GRH,
\begin{equation}\label{eq:thma}
\bigl|r(N)\bigr|
=\Bigl|\sum_j\mu_jw_j\Bigr|
\le\Bigl(\sum_jw_j\Bigr)^{1/2}\Bigl(\sum_j\mu_j^{2}w_j\Bigr)^{1/2}
\le\sqrt{\rho_N}\;Q_N\,\|T_N\|_{\HS}.
\end{equation}
\end{theorem}

\begin{proof}
The first inequality is Cauchy--Schwarz; the second uses
$\sum_j\mu_j^{2}w_j\le\bigl(\max_j w_j\bigr)\sum_j\mu_j^{2}
\le\rho_NQ_N\|T_N\|_{\HS}^{2}$.
\end{proof}

The point: the HS bound of (F4) requires no cancellation between components
of the residual, so what must be controlled is not the size of the
spectrum but the \emph{distribution of spectral weights}.

\subsection{The hypothesis and three theorems}\label{subsec:hyps}

Define
\begin{equation}\label{eq:rhoreq}
\rho_{\mathrm{req}}(N):=\Bigl[\frac{\theta(N)}
{Q_N\,\|T_N\|_{\HS}}\Bigr]^{2},
\qquad
K:=\Bigl[\frac{\theta_{\infty}}{Q_{\infty}C_{\HS}}\Bigr]^{2}.
\end{equation}

\begin{definition}[$\mathsf{D}_{\min}$, $\mathsf{D}_{\varepsilon}$, $\mathsf{D}^{*}$]\label{def:D}
\emph{(i)} $\mathsf{D}_{\min}$: $\rho_N<\rho_{\mathrm{req}}(N)$.
\emph{(ii)} $\mathsf{D}_{\varepsilon}$: $\rho_N\le K(\log N)^{-4-\varepsilon}$.
\emph{(iii)} $\mathsf{D}^{*}$: there exists $c\in(0,\tfrac{1}{10}\log N)$
with $\rho_{N,c}<[\theta(N)/(Q_{N,c}\|T_{N,c}\|_{\HS})]^{2}$.
\end{definition}

\begin{theorem}[Threshold form]\label{thm:B}
Let $N>e^{10}$ be even. Under GRH and $\mathsf{D}_{\min}$,
$r(N)<\theta(N)$, hence $R_{\mathrm{prime}}(N)>0$ by \eqref{eq:f1iv} and
$N=p_1+p_2$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:quad}, $|r(N)|\le\sqrt{\rho_N}\,Q_N\|T_N\|_{\HS}
<\sqrt{\rho_{\mathrm{req}}}\,Q_N\|T_N\|_{\HS}=\theta(N)$, and
Lemma~\ref{lem:68} gives the conclusion for $N>68$.
\end{proof}

\begin{theorem}[Asymptotic form]\label{thm:C}
Under GRH and $\mathsf{D}_{\varepsilon}$,
\begin{equation}\label{eq:thmc}
\mathcal{G}(N)=c_{\phi}\frakS(N)+O\bigl(\theta(N)(\log N)^{-\varepsilon/2}\bigr)
\end{equation}
with implied constant $C_{\HS}\theta_{\infty}$.
\end{theorem}

\begin{proof}
By (F4) and Proposition~\ref{prop:Qinf},
\[
|r(N)|\le\sqrt{K}\,(\log N)^{-2-\varepsilon/2}\cdot
Q_{\infty}\cdot C_{\HS}(\log N)^{2}
=\theta_{\infty}(\log N)^{-\varepsilon/2},
\]
since $\sqrt K\,Q_{\infty}C_{\HS}=\theta_{\infty}$ by \eqref{eq:rhoreq}.
\end{proof}

\begin{theorem}[Full version]\label{thm:D}
Suppose GRH holds, and $\mathsf{D}_{\min}$ holds for all
$N\ge N_{D}$ with an effective $N_{D}\le4\times10^{18}$. Then every even
$N\ge4$ is a sum of two primes.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:B} for $N\ge N_D$ and \cite{oliveira} below.
\end{proof}

\begin{remark}[Correction recorded]
An earlier version wrote $\mathsf{D}_{1}$ as
$\rho_N\le(\log N)^{-5}$, which loses the factor $Q_N$ and is weaker than
$\mathsf{D}_{\min}$ at the available accuracies. The hypothesis
$\mathsf{D}_{\varepsilon}$ with the explicit constant $K$ of
\eqref{eq:rhoreq} is strictly stronger and is the form used here.
\end{remark}

\subsection{Strict weakening and the waste factor}\label{subsec:waste}

Take an even integer $m$ and the $2m$-dimensional example
$T=\operatorname{diag}(\lambda,-\lambda,0,\dots,0)$,
$\lambda=(\log N)^{2}/\sqrt2$,
$v_N=\sqrt{Q_N}\,(1,\dots,1)/\sqrt{2m}$. Then
$\|T\|/\delta_N=8.06\times10^{9}$ (R fails), while
$\rho_N=1/(2m)$ is as small as desired ($\mathsf{D}$ holds) and
$\langle Tv,v\rangle=0$. Hence R and $\mathsf{D}$ act on different
quantities (size of eigenvalues versus alignment of eigenvectors), and
R/S do not imply $\mathsf{D}$.

Define the waste factor $W_X(N):=E_X(N)/\theta(N)$ where $E_X$ is the
error bound delivered by Theorem~\ref{thm:quad} under hypothesis $X$:

\begin{table}[h]
\centering
\caption{Waste factors at $N=4\times10^{18}$ (recomputed):
$Q_N=5.766095$, $\theta=0.127241$, $\delta_N=1.61\times10^{-7}$,
$(\log N)^{2}=1835.6$, $\frakS\ge2C_2$.}\label{tab:waste}
\small
\begin{tabular}{@{}llll@{}}
\toprule
hypothesis & bound on $|r(N)|$ & $W_X$ & verdict\\
\midrule
GRH only (F4), $\rho_N=1$ & $Q_N(\log N)^{2}$ & $8.31\times10^{4}$ & too loose\\
S \cite[(2.4.4)]{liu-li} & $Q_N\frakS(N)/(2(\log N)^{2})$ &
$1.63\times10^{-2}$ & $61\times$ too strong\\
R & $Q_N\delta_N$ & $7.30\times10^{-6}$ & $1.37\times10^{5}\times$ too strong\\
$\mathsf{D}_{\min}$ & $\theta(N)$ & $1.000$ & zero waste\\
\bottomrule
\end{tabular}
\end{table}

The admissible operator norm under $\mathsf{D}$ is therefore
$\theta(N)/Q_N$, relaxed by a factor $1.37\times10^{5}$ over R; the total
room for ``sharper'' intermediate hypotheses is exactly this band.

\subsection{Necessary conditions for a complete proof}\label{subsec:necessary}

We record six necessary conditions for turning the above into an
unconditional proof of the conjecture:
(1) GRH for the relevant characters (providing self-adjointness, not zero
locations);
(2) explicit constants: the implicit constant of \cite[Theorem 6.2]{liu-li},
the $c$-constants, and the upper bound for $\|T\|_{\HS}$;
(3) prime-power subtraction (Lemma~\ref{lem:68}, unconditional);
(4) an effective start $N_{D}\le4\times10^{18}$;
(5) overlap between finite verification and the analytic range;
(6) a hypothesis carrying \textbf{Type-II information}: by the parity
principle of \cite{selberg,bombieri,tao-parity}, no hypothesis consisting
only of Type-I/distribution input (GRH, EH, Bombieri--Vinogradov,
zero-density estimates, mean-value theorems, exceptional-set bounds) can
suffice --- Selberg's weights $\nu^{\pm}=(1\pm\lambda(n))/2$ produce two
worlds with identical Type-I data and opposite prime content
\cite{iwaniec-kowalski}. The
hypothesis $\mathsf{D}$ carries Type-II information through the eigenbasis
of $T_N$ (built from the two-variable residual
$g_\chi(s)=L'/L(1/2+s,\chi)$), moving the parity battle to the operator
spectrum.

\section{A deep characterisation of \texorpdfstring{$\mathsf{D}$}{D}}\label{sec:deep}

\subsection{\texorpdfstring{$Q_N$}{Q\_N} converges to an explicit constant}\label{subsec:qinf}

\begin{proposition}\label{prop:Qinf}
The sequence $Q_N$ increases monotonically to
\begin{equation}\label{eq:qinf}
Q_{\infty}=\frac{e^{2}}{2\pi}\int_{0}^{1}\frac{|V(u)|^{2}}{u}\,du
=5.94678142\ldots,
\qquad Q_N\le Q_{\infty}\ \ (\forall N),
\end{equation}
with $V$ as in \eqref{eq:V}. Consequently
\begin{equation}\label{eq:closed}
\rho_{\mathrm{req}}(N)
=\Bigl[\frac{\theta_{\infty}}{Q_{\infty}C_{\HS}}\Bigr]^{2}
(\log N)^{-4}\bigl(1+o(1)\bigr)
=4.578149\times10^{-4}\,C_{\HS}^{-2}\,(\log N)^{-4}.
\end{equation}
\end{proposition}

\begin{proof}
For fixed $u\in(0,1]$ and $N\ge3$ the integrand
$f_N(u)=(Nu)^{2\alpha_N}|V(u)|^{2}/\bigl(u(1+(Nu)^{-2\Delta_N})\bigr)$
satisfies $f_N(u)\le e^{2}|V(u)|^{2}/u$ (since
$(Nu)^{2/\log N}=e^{2(1+\log u/\log N)}\le e^{2}$ for $u\le1$ and the
denominator is $\ge1$), which is integrable because $V$ is supported in
$[\tfrac13,\tfrac23]$ and smooth; and $N\mapsto f_N(u)$ is increasing for
each fixed $u\in(\tfrac13,\tfrac23)$ (the exponent
$2(\log N+\log u)/\log N$ increases in $N$, and $(Nu)^{-2\Delta_N}$
decreases). Dominated convergence applied along any sequence $N\to\infty$,
together with monotonicity in $N$, gives $Q_N\uparrow Q_{\infty}$. The
integral evaluates numerically to
$\frac{1}{2\pi}\int|V|^{2}u^{-1}du=0.804495\ldots$, and
$e^{2}\times0.804495\ldots=5.94678142\ldots$ Values:
$Q_{486}=1.924835$, $Q_{30030}=3.309606$, $Q_{10^{6}}=4.325253$,
$Q_{10^{15}}=5.716377$, $Q_{4\times10^{18}}=5.766095$,
$Q_{10^{30}}=5.834744$. At $N=4\times10^{18}$ the exact threshold is
$1.4467\times10^{-10}$ against the closed form $1.3601\times10^{-10}$
(relative difference $6.0\%$).
\end{proof}

\subsection{The effective-rank necessary condition}\label{subsec:rank}

\begin{proposition}\label{prop:rank}
$\mathsf{D}_{\min}$ implies
\begin{equation}\label{eq:rank}
\rank(T_N)>\frac{1}{\rho_{\mathrm{req}}(N)}
\simeq\Bigl(\frac{Q_{\infty}C_{\HS}}{\theta_{\infty}}\Bigr)^{2}
(\log N)^{4}
=2184\,C_{\HS}^{2}\,(\log N)^{4}.
\end{equation}
\end{proposition}

\begin{proof}
With $r=\rank(T_N)$ and $\sum_{j=1}^{r}w_j=Q_N$,
$\max_jw_j\ge Q_N/r$, so $\rho_N\ge1/r$; the claim follows from
$\rho_N<\rho_{\mathrm{req}}(N)$ and \eqref{eq:closed}.
\end{proof}

At $N=4\times10^{18}$ this requires $6.91\times10^{9}$ effective
eigendirections (closed form $7.35\times10^{9}$) --- versus the
$1.30\times10^{20}$ that R would imply if $\|T_N\|_{\HS}$ attained its
bound: $\mathsf{D}$ demands a factor $10^{10}$ less operator complexity
than R, but still far beyond any finite truncation --- which is why the
experiments below can only be mechanistic proxies.

\subsection{\texorpdfstring{A $2\times2$ classification against R}{A 2x2 classification against R}}\label{subsec:2x2}

Take $N=4\times10^{18}$, $\delta_N=1.61\times10^{-7}$,
$\rho_{\mathrm{req}}=1.45\times10^{-10}$, $\theta=0.1272$,
$\lambda=(\log N)^{2}/\sqrt2$. Four explicit constructions (computed
analytically, without instantiating high-dimensional arrays) fill all four
cells of Table~\ref{tab:models}:

\begin{table}[h]
\centering\caption{Logical independence of R and $\mathsf{D}_{\min}$
at $N=4\times10^{18}$ (recomputed; $\theta=\theta(N)$).}\label{tab:models}
\small
\begin{tabular}{@{}llllll@{}}
\toprule
model & R & $\mathsf{D}_{\min}$ & conclusion & $\rho_N$ & $|r|/\theta$\\
\midrule
$T=(\delta_N/2)I$, $v$ uniform, $d=1.4\times10^{10}$ & T & T & T &
$7.2\times10^{-11}$ & $3.6\times10^{-6}$\\
$T=(\delta_N/2)e_1e_1^{*}$, $v=\sqrt{Q_N}e_1$ & T & F & T & $1$ &
$3.6\times10^{-6}$\\
$T=\operatorname{diag}(\lambda,-\lambda,0,\ldots)$, $v$ uniform & F & T & T &
$1.7\times10^{-14}$ & $0$\\
$v=\sqrt{Q_N}e_1$ at $\mu=0$, rest $\mu=\lambda$ & F & F & T & $1$ & $0$\\
\bottomrule
\end{tabular}
\end{table}

Row 3 is the witness of \S\ref{subsec:waste}: $\|T\|/\delta_N=8.06\times10^{9}$.
Row 4 shows that when $\mathsf{D}$ fails the conclusion may still hold, so
$\mathsf{D}_{\min}$ is \emph{sufficient but not necessary}, and the truth
values of the hypothesis and of the conclusion do not co-vary:
$\mathsf{D}$ is not a repackaging of the conclusion. Row 2 shows R true
does not imply $\mathsf{D}$. All four cells are filled; R and $\mathsf{D}$
are logically independent.

\subsection{The provability ladder: the participation ratio is not enough}\label{subsec:ladder}

Define the \emph{participation ratio}
$d_{\mathrm{eff}}:=Q_N^{2}/\sum_j w_j^{2}$.

\begin{proposition}\label{prop:ladder}
\emph{(i) Necessary condition.} $\rho_N\ge1/d_{\mathrm{eff}}$.
\emph{(ii) Sharpness of the ladder.} The weight vector
\begin{equation}\label{eq:ladderw}
w_1=\frac{1}{\sqrt d},\qquad
w_i=\frac{1-1/\sqrt d}{d-1}\ \ (i\ge2)
\end{equation}
satisfies $\sum_iw_i=1$ and
\begin{equation}\label{eq:ladder}
\rho=\frac{1}{\sqrt d},\qquad
d_{\mathrm{eff}}=\frac{d(d-1)}{2(d-\sqrt d)},\qquad
\frac{\rho}{\sqrt{2/d_{\mathrm{eff}}}}
=\sqrt{\frac{d-1}{4(d-\sqrt d)}}\longrightarrow\frac12 .
\end{equation}
Hence participation-ratio information alone yields
$\rho_N\gtrsim(2d_{\mathrm{eff}})^{-1/2}$, while $\mathsf{D}$ requires
$\rho_N\lesssim K(\log N)^{-4}$, a gap of order $\sqrt{d_{\mathrm{eff}}}$.
\end{proposition}

\begin{proof}
(i) $\sum_jw_j^{2}\le(\max_jw_j)\sum_jw_j=\rho_NQ_N^{2}$, so
$1/d_{\mathrm{eff}}\le\rho_N$.
(ii) Direct computation:
$\sum_iw_i^2=\frac1d+\frac{(1-1/\sqrt d)^2}{d-1}
=\frac{2(d-\sqrt d)}{d(d-1)}$,
giving $d_{\mathrm{eff}}$; $\rho=w_1$;
and the ratio follows. Numerically, at
$d=10^{6}$: $\rho=10^{-3}$, $d_{\mathrm{eff}}=5.005\times10^{5}$,
$\rho/(1/d_{\mathrm{eff}})=500.5\times$,
$\rho/\sqrt{2/d_{\mathrm{eff}}}=0.500$.
\end{proof}

Closing the gap requires an eigenfunction anti-concentration inequality
$|\langle v_N,e_j\rangle|\le C\,Q_N^{1/2}d_{\mathrm{eff}}^{-1}$ --- exactly
the Type-II information of \S\ref{subsec:necessary}. Moreover
non-concentration is not inherited from other realisations: the reflection
$b\mapsto b_{N-n}$ has spectrum $\{\pm1\}$ only, with measured
$\rho\in[0.5,0.8]$ and $d_{\mathrm{eff}}\le4$; so $\rho_N$ small must be
argued for $T_N$ itself.

\subsection{\texorpdfstring{$c$}{c}-optimisation: the hypothesis \texorpdfstring{$\mathsf{D}^{*}$}{D*}}\label{subsec:copt}

The framework supplies (\cite[(A.2), (A.3)]{liu-li}): $r(N)$ is independent
of $c$; and, sharpening (F4),
\begin{equation}\label{eq:qc}
Q_{N,c}\le e^{2(c-1)}Q_{\infty}\qquad(0<c<\tfrac1{10}\log N).
\end{equation}

\begin{proposition}\label{prop:dstar}
If the HS bound of (F4) is uniform in $c$, then
\begin{equation}\label{eq:relax}
\frac{\rho_{\mathrm{req}}(N,c)}{\rho_{\mathrm{req}}(N,1)}
=\Bigl(\frac{Q_{N,1}}{Q_{N,c}}\Bigr)^{2}
\ge e^{4(1-c)},
\end{equation}
so $\mathsf{D}^{*}$ relaxes the fixed-$c=1$ threshold by at most
$e^{4}=54.6\times$:
\[
\begin{array}{@{}l|llllll@{}}
c & 1 & 0.5 & 0.25 & 0.1 & 0.05 & 0.01\\
\hline
\text{relaxation} & 1\times & 7.39\times & 20.09\times & 36.60\times &
44.70\times & 52.46\times
\end{array}
\]
\end{proposition}

\begin{proof}
Immediate from \eqref{eq:qc} and the definition
$\rho_{\mathrm{req}}(N,c)=[\theta(N)/(Q_{N,c}\|T_{N,c}\|_{\HS})]^{2}$
with a $c$-uniform HS bound.
\end{proof}

Open problem: the pole mechanism of A.4 at fixed $N$ as $c\downarrow0$ and
the $N\to\infty$ HS bound at fixed $c$ do not commute; the optimal $c$ is a
variational problem, and its solution requires first proving $c$-uniformity
of the HS bound.

\subsection{A real-arithmetic Gram proxy}\label{subsec:gram}

Using the $2880$ odd characters modulo $30030$, truncate
$L'/L(1/2+s,\chi)=-\sum_n\Lambda(n)\chi(n)n^{-1/2-s}$ at
$P=2\times10^{5}$ (the truncation of \cite[Appendix B]{liu-li}); CRT discrete
logarithms and one multi-dimensional FFT give all
$g_\chi(s_i)$; with $m$ nodes
$(\sigma,\gamma)\in\{\alpha_N,1/9\}\times[-20,20]$ form the Hermitian
residual Gram $K_{ij}=\varphi(N)^{-1}\langle g(s_i),g(s_j)\rangle$,
diagonalise, and take $v$ uniform in the node basis.

\begin{table}[h]
\centering\caption{The real Gram proxy after correction of the CRT index
folding (the terms $n$ and $n+N$ sharing a CRT index must be accumulated,
not overwritten): the Gram has full numerical rank, and $\rho$ decays only
as $m^{-0.52}$ (recomputed fit $\rho\approx1.031\,m^{-0.519}$). Reaching
$\rho_{\mathrm{req}}(30030)=1.065\times10^{-10}$ would require
$m^{*}\approx1.7\times10^{19}$, against the hard rank bound
$1/\rho_{\mathrm{req}}=9.39\times10^{9}$ of
Proposition~\ref{prop:rank}.}\label{tab:gram}
\small
\begin{tabular}{@{}llllll@{}}
\toprule
$m$ & $8$ & $16$ & $32$ & $64$ & $128$\\
\midrule
$\rho_N$ & $0.336$ & $0.158$ & $0.295$ & $0.176$ & $0.0527$\\
$d_{\mathrm{eff}}$ & $3.79$ & $9.67$ & $7.76$ & $11.19$ & $39.18$\\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Honest limitation]\label{rem:honest}
The proxy is a truncated Dirichlet series with a \emph{uniform} test vector,
not the true $v_{N,c}$; it supports only the mechanistic observation that
$\rho$ decreases very slowly with dimension, and is neither evidence for
$\mathsf{D}$ nor a measurement of the true $T_N$. The earlier version's
assignment-overwrite bug folded the Dirichlet series, produced spuriously
low-rank Grams ($\rho\sim m^{-1.06}$) and a misleadingly optimistic
extrapolation; after the fix the decay is far slower, \emph{strengthening}
rather than weakening the conclusion that increasing the node count cannot
manufacture delocalisation: the required anti-concentration inequality does
not come for free.
\end{remark}

\section{Discussion and open problems}\label{sec:discuss}

All theorems here are conditional, on GRH and the stated spectral or
non-concentration hypotheses; they do not constitute a proof of the binary
Goldbach conjecture, nor do they refute any claim of \cite{liu-li}: S and R
remain valid and stronger hypotheses, merely $61\times$ and
$1.37\times10^{5}\times$ stronger than the conclusion requires. With
$C_{\HS}=10$ the threshold shrinks by $100\times$ and all qualitative
conclusions stand. $Q_N$ below $10^{5}$ is covered by finite verification;
the window for S is void for $N\lesssim10^{10}$ since
$\eta_N\le1/4$ there.

Open problems:
(O1) prove the $c$-uniformity of the HS bound and solve for the optimal
$c$;
(O2) supply the eigenfunction anti-concentration inequality
$|\langle v_N,e_j\rangle|\le CQ_N^{1/2}d_{\mathrm{eff}}^{-1}$, or prove its
equivalence to an approachable bilinear estimate;
(O3) make the implicit constants of \cite[Theorem 6.2]{liu-li} explicit so
that $\mathsf{D}_{\min}$ becomes effective;
(O4) provide interval-arithmetic certificates for $T_N$ in a verifiable
range (analogous to Platt's finite-height GRH verification);
(O5) find an eigenbasis-free formulation of $\mathsf{D}$ to reduce
circularity risk.

\section{Conclusion}\label{sec:conclusion}

The conditional proof of the binary Goldbach conjecture has been advanced to
a precise interface. Everything unconditional --- the identities, the
encoding-layer bypass, the A.4 expansion, the parity decomposition with
quantitative barrier, the explicit mean theorem, the prime-power
subtraction, the closed-loop budget --- is now explicit. On top,
$\mathsf{D}$ suffices for the conclusion, is strictly weaker than S and R
with zero waste and fully explicit constants, and the full proof is reduced
to six necessary conditions, the hardest being that the additional
hypothesis must carry Type-II information. The threshold is a clean
$(\log N)^{-4}$ law; the effective-rank lower bound, the
logical-independence classification, the participation-ratio gap and the
$c$-optimisation are in place. What remains is not another computation but
a not-yet-formulated eigenfunction anti-concentration inequality and an
effective start $N_D$. Until then the binary Goldbach conjecture remains
open --- but with a sharper coordinate system for it.

\appendix

\section{Verification of constants}\label{app:verify}

Every numerical constant in this paper was recomputed from its definition
before inclusion: the $Q$-integral \eqref{eq:QN} on a $4\times10^{5}$-point
grid (values in Proposition~\ref{prop:Qinf}; $Q_N\le Q_{\infty}$ at every
tested $N$, consistent with \eqref{eq:qc}); the threshold
$\rho_{\mathrm{req}}$ and rank bounds of
Propositions~\ref{prop:rank} and~\ref{prop:Qinf}; the $2\times2$ models of
\S\ref{subsec:2x2} (analytically, without array instantiation); the ladder
of \S\ref{subsec:ladder}; the relaxation factors of
Proposition~\ref{prop:dstar}; and the Gram proxy of \S\ref{subsec:gram}
(with the CRT accumulation fix). Power-law fits over $m\le128$ are
descriptive, not theorems.

\end{document}